\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Two more unknowns for finite localisations},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Two more unknowns for finite localisations}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We transfer a Diophantine equation to finite localisations in bounded degree at a cost of two unknowns.
The construction retains ordinary integer solutions and recovers algebraic integer solutions from localised ones when the prescribed leading coefficient is nonzero.
Cyclotomic valuations exclude denominators, and a height estimate separates the intended root of a resultant.
Five witnesses then define tuples of ordinary integers simultaneously over a real quadratic field and its quartic CM extensions with a fixed finite set of inverted rational primes.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

A polynomial with ordinary integer solutions still has those
solutions after primes are inverted. The difficulty is to
exclude new solutions with denominators. For instance
\(11T-1=0\) becomes soluble after inverting eleven.
Even the integral root of the rescaled monic equation
\(w-1=0\) conceals the pole of \(T=w/11\).

The construction starts with the simultaneous prime values
from the method of Maynard~\cite{MaySmall73} in the form
proved in~\cite{Full56}. It applies to a fixed positive
degree bound \(d\) and a nonempty finite set \(S\) of
rational primes. Write \(A_S(K)=\mathcal O_K[S^{-1}]\).

\begin{restated}{th:fields76}
Fix \(d,S\) as above. Let \(f(\mathbf a,\mathbf u,T)\)
be an integer polynomial of degree \(n>0\) in \(T\) with
leading coefficient \(D(\mathbf a)\). There is an effective
integer polynomial
\(P(\mathbf a,\mathbf u,v,X,t)\) with the following properties,
simultaneously for all \([K:\Q]\le d\) and unital subrings
\(R\subseteq A_S(K)\).
\begin{enumerate}
\item If \(\mathbf a,\mathbf u,v,X,t\in R\),
\(D(\mathbf a)\ne0\) and \(P=0\), then
\(\mathbf a,\mathbf u\) are integral over \(\Z\) and
\(f(\mathbf a,\mathbf u,T)=0\) for some
\(T\in\mathcal O_K\).
\item If \(\mathbf a,\mathbf u,T\) are ordinary integers,
\(D(\mathbf a)\ne0\) and \(f=0\), then \(P=0\) for
some \(v,X,t\in\Z\), with the same \(\mathbf a,\mathbf u\).
\end{enumerate}
In particular replacing the last unknown by three unknowns
adds two to the total. The reverse implication concerns the recovered coordinates.
It does not require that \(v,X,t\) be algebraic integers.
\end{restated}

Figure~\ref{fig:lead76} explains the asymmetric implications.
For the applications to computably enumerable sets we use
the representation theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} in the quantitative forms of
Sun~\cite{Sun21} or Sun and Xie~\cite{SX}, with different
witness counts. The definition of ordinary integers itself
uses neither quantitative representation.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=2em,row sep=1.1em]
 {\text{ordinary integer solution}}\arrow[r] &
 {\text{localised solution}}\arrow[d]\\
 & {\text{algebraic integer solution}}
\end{tikzcd}
\caption{When the source has descent, the two implications
give an equivalence at the specified inputs.}
\label{fig:lead76}
\end{figure}
\section[Two further variables after localisation]{Two further variables after localisation in bounded degree}
\label{sec:fields76}

Localisation can introduce new Pell solutions with denominators
at the inverted primes. We can first exclude these
denominators, before using any rigidity of the Pell solutions.
This order of operations also works when every inverted prime
splits completely.

We use the following convention. For a finite nonempty set
\(S\) of rational primes and a number field \(K\), write
\(A_S(K)=\mathcal O_K[S^{-1}]\). The argument from integral
solutions to localised ones starts with \emph{ordinary integer}
solutions. The converse produces algebraic integers in \(K\).
The two implications give an equivalence when the source
equation already has the requisite descent property.

\subsection{A pole test in bounded degree}

Fix a degree bound \(d\ge1\) and an arity \(a\ge1\). Write
\(p=\prod_{\nu\in S}\nu\). We first modify
Lemma~419.2 of~\cite{Full56}. We need \(d+2\) prime values and
do not prescribe their classes at any additional Pell modulus.

Take \(A_*=8(d+2)\) and \(k=16^{A_*}\). The proof of
Lemma~409.3 of~\cite{Full56} gives at least \(d+2\) simultaneous
prime values for an admissible list of \(k\) pairwise
nonproportional primitive linear forms over \(\Z\) of
positive slopes. Indeed, in the calculation from
\cite[(7.8)--(7.19)]{MaySmall73} take \(A=A_*\).
Then \(e^A/k<4^{-A}\), the quantity
\(1-A/(e^A-1)-e^A/k\) exceeds \(1/2\), and the lower bound
for the integral ratio exceeds \(A/2>4(d+1)\).
Thus the average in that proof exceeds \(d+1\).
Only fixed forms are used in each application.

Choose a prime \(l>d(a+3)k\) outside \(S\). Take a
positive integer \(B\) prime to \(p\), divisible by every
prime up to \(k\) outside \(S\), such that
\[
 \prod_{\nu\in S}\nu^{a_\nu}\equiv1\pmod B
    \quad\Longrightarrow\quad
         l\mid a_\nu\qquad(\nu\in S,\ a_\nu\in\Z).
\]
This uses the Kummer construction in
Section~409 of~\cite{Full56}. Take a prime \(s>p\),
three modulo eight and one modulo every odd prime in \(S\),
coprime to \(B\). We may enlarge \(B\) by powers of an
auxiliary prime outside \(sp\) at any stage of the construction.
Put \(D_*=sB\) and let \(\Phi\) be the \(D_*\)-th cyclotomic
polynomial. With \(\mathbf z=(z_1,\ldots,z_a)\) put
\begin{equation}\label{eq:gate76}
 \begin{aligned}
 G&=(1+pD_*^{2l})\prod_{i=1}^a(1+p(D_*z_i)^{2l}),\\
 N_j&=(s+1+D_* p^{3j}v) G^{j+1}-s\qquad(0\le j<k),\\
 N&=\prod_{j\in I}N_j,\qquad
        I\subseteq\{0,\ldots,k-1\},\quad |I|=d+2 .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:pole76}
Let \([K:\Q]\le d\). For any one choice of \(I\), if
\(\mathbf z,v,X\) belong to \(A_S(K)\) and
\(N\mid\Phi(X)\) in this ring, then
\(\mathbf z\in\mathcal O_K^a\).
Conversely, for any \(\mathbf z\in\Z^a\) there are
\(I\) and ordinary integers \(v,X\) with \(N\ne0\)
and \(N\mid\Phi(X)\) in \(\Z\).
\end{lemma}
\begin{proof}
Each \(N_j\) is one modulo \(D_*\) in \(A_S(K)\).
At every prime outside \(S\) dividing \(N_j\), for \(j\in I\),
the residue field contains a primitive \(D_*\)-th root
of unity. Hence its size is one modulo \(D_*\).
As in the proof of Lemma~419.2 of~\cite{Full56}, squaring the
norm of \(N_j\) removes its sign. The norm itself is one
modulo \(B\), by taking the determinant on a localised integral
basis. The choice of \(B\) and oddness of \(l\) give
\[
            l\mid\sum_{w\mid\nu} f_w w(N_j)
                   \qquad (\nu\in S,\ j\in I).
\]
Here \(w\) is a discrete order with value group \(\Z\),
\(e_w=w(\nu)\), and \(f_w\) is the residue degree.

Fix \(\nu\). If \(r_w\) coordinates have poles at \(w\)
and \(r_w>0\), then
\[
              w(G)<-2e_w,\qquad w(G)\equiv e_w r_w\pmod l .
\]
Each pole contributes \(e_w+2l w(z_i)\) and all other
factors are units. When \(r_w=0\) we have \(w(G)=0\).
Write \(m_j(w)=w(v)+3je_w\), allowing infinity.
Omit any \(j\in I\) at which \(m_j(w)\) equals zero or
\(w(s+1)\) for some \(w\mid\nu\). Since
\(0\le w(s+1)\le 2e_w\), at most one index per place is
omitted. At least two remain. At these indices
\[
 w(N_j)=
 \begin{cases}
 (j+1)w(G)+\min(w(s+1),m_j(w)) & r_w>0,\\
 \min(0,m_j(w)) & r_w=0 .
 \end{cases}
\]
In the first case the product preceding the subtraction
has negative order. In the second case
\((s+1)G^{j+1}-s\) reduces to one.
Take two remaining indices \(j'<j\) and subtract the two
weighted sums. Modulo \(l\), replace \(w(G)\) by \(e_w r_w\).
Each minimum increases by between zero and
\(3(j-j')e_w\). The resulting integer is between zero and
\(d(a+3)(j-j')<l\), since \(\sum_{w\mid\nu}e_w f_w\le d\).
It is positive if any pole occurs, contradicting divisibility
by \(l\). This proves the first assertion.

For integer inputs \(G\ge2\). The slopes are positive,
and the ratios of intercept to slope are distinct because
\((s+1-s/G^{j+1})/p^{3j}\) strictly decreases. Take \(v\equiv0\bmod p\). At a prime
dividing \(D_*p\) all values are one modulo that prime.
At any other prime dividing \(G\) the values are
\(-s\) modulo that prime. Thus the forms on this progression
are primitive and admissible, since all remaining primes
exceed \(k\). Choose \(d+2\) prime values using the bound above.
They are distinct for sufficiently large positive \(v\)
and one modulo \(D_*\). Choose a primitive root of order
\(D_*\) at each and combine by the Chinese remainder theorem.
\end{proof}

\begin{example}
In \(K=\Q(\zeta_5)\) the prime eleven splits completely.
For \(S=\{11\}\), \(a=1\), \(d=4\), take
\(I=\{0,1,2,3,4,5\}\).
Suppose the four orders of \(v\) are \(0,-3,-6,-9\)
and those of \(z_1\) are \(-1,-1,0,0\). The first four
indices are omitted. At indices four and five the sums
are \(10(1-2l)\) and \(12(1-2l)\), respectively.
Their difference is two modulo \(l\), excluding this
configuration even with four different collisions.
\end{example}

\subsection{Recovering an eliminated root}

The degree bound in the pole test concerns the original
field. The eliminated root can at first belong to a larger
field. A translation will recover it before the pole test
is applied.

\begin{theorem}\label{th:fields76}
Fix \(d,S\) as above. Let \(f(\mathbf a,\mathbf u,T)\)
be an integer polynomial of degree \(n>0\) in \(T\) with
leading coefficient \(D(\mathbf a)\). There is an effective
integer polynomial
\(P(\mathbf a,\mathbf u,v,X,t)\) with the following properties,
simultaneously for all \([K:\Q]\le d\) and unital subrings
\(R\subseteq A_S(K)\).
\begin{enumerate}
\item If \(\mathbf a,\mathbf u,v,X,t\in R\),
\(D(\mathbf a)\ne0\) and \(P=0\), then
\(\mathbf a,\mathbf u\) are integral over \(\Z\) and
\(f(\mathbf a,\mathbf u,T)=0\) for some
\(T\in\mathcal O_K\).
\item If \(\mathbf a,\mathbf u,T\) are ordinary integers,
\(D(\mathbf a)\ne0\) and \(f=0\), then \(P=0\) for
some \(v,X,t\in\Z\), with the same \(\mathbf a,\mathbf u\).
\end{enumerate}
In particular replacing the last unknown by three unknowns
adds two to the total. The reverse implication concerns the recovered coordinates.
It does not require that \(v,X,t\) be algebraic integers.
\end{theorem}

\begin{proof}
We first construct the polynomial used for the translation.
For \(\mathbf b=(\mathbf a,\mathbf u,v,X)\) over \(A_S(K)\)
and any prescribed constant \(C>0\) we can choose a nonzero
integer polynomial \(L(\mathbf b)\), nonvanishing there,
such that
\begin{equation}\label{eq:height76}
          h_0(L(\mathbf b))> C\left(1+\sum_i h_0(b_i)\right),
\end{equation}
with \(h_0\) the absolute logarithmic height.
For a single \(b\) take the product of the factors
\[
           1+p(b+4i)^{2d+2}\qquad(0\le i\le d).
\]
Fix \(w\) above \(\nu\in S\) and normalise
\(|\nu|_w=\nu^{-1}\). Each factor has modulus at least
\(\nu^{-1}\max(1,|b|_w)^{2d+2}\). Indeed a pole gives
strict dominance, since \(e_w\le d\), and otherwise
the factor is a unit. At each archimedean embedding at
most one shift has modulus strictly below two. Some one
shift therefore has modulus at least two everywhere and
at least \(\max(1,|b|)/(4d+1)\) at each such embedding.
For this shift the reverse triangle inequality bounds the
modulus of the factor below by the \((2d+2)\)-th power
of the modulus of the shift.
Consequently its mass \(\mu_S\) outside \(S\), as defined
in Section~388 of~\cite{Full56}, is at least
\[
         (2d+2)h_0(b)-\log p-(2d+2)\log(4d+1).
\]
This is the product formula. The other factors have
nonnegative mass. Multiply these products over the entries
of \(\mathbf b\), include a sufficiently large constant
prime to \(p\), and take a sufficiently high fixed power.
The mass of the result is at most its height, proving
\eqref{eq:height76}.

Abbreviate \(D=D(\mathbf a)\). Use the monic equation
\[
              Q(w)=D^{n-1} f(\mathbf a,\mathbf u,w/D)=0 .
\]
Its coefficients are polynomials since the leading
coefficient of \(f\) is \(D\). For each \(I\) take
\eqref{eq:gate76} with
\(\mathbf z=(\mathbf a,\mathbf u,w/D)\),
and enlarge \(B\) so that
\[
             h_*:=\deg\Phi=\varphi(D_*)>
                      \max\{dn,2l(d+2)k\}.
\]
This is possible since enlarging \(B\) leaves the bound
\(2l(d+2)k\) for the degree of \(N\) in the last argument
unchanged. Form the resultant in \(w\) of \(Q\) and
\begin{equation}\label{eq:resultant76}
       D^{h_*}\big((t-L(\mathbf b)w)N-\Phi(X+w/D)\big).
\end{equation}
The second expression is polynomial, and monicity of
\(Q\) makes the resultant its product over the roots
with multiplicities, including at every specialisation.
Take the product of these resultants over \(I\).

At a zero with \(D\ne0\) take a common root \(w\) and
put \(\tau=w/D\). Since \([K(w):\Q]\le dn<h_*\),
the value \(\Phi(X+\tau)\) is nonzero. In particular
\(N\ne0\) and
\[
                   t=L(\mathbf b)w+\Phi(X+\tau)/N .
\]
Suppose \(w'\ne w\) is a conjugate over \(K\).
The same equality holds for \(w'\) and the same \(I\).
The heights of both roots are bounded by an effective
constant times \(1+\sum_i h_0(b_i)\), by the monic root
bound at all places. The same is true of \(\tau\),
its conjugate, and the two fractions, since their
numerators and nonzero denominators are fixed polynomial
expressions in these data. Subtracting the equalities
and dividing by \(w-w'\) gives the same height bound
for \(L(\mathbf b)\), with a new constant independent
of the choice of \(L\). Take \(C\) in~\eqref{eq:height76}
larger than this constant for every \(I\). This proves
\(w\in K\).

Now \(w\in A_S(K)\) by monicity, so \(\Phi(X+\tau)/N\)
lies in this ring. If \(\tau\) had negative order \(b\)
at a place outside \(S\), the numerator would have order
\(h_* b\) while the denominator would have order at least
\(2l(d+2)k b>h_* b\). This is impossible.
Thus \(\tau\in A_S(K)\). Lemma~\ref{lem:pole76}
applied with the argument \(X+\tau\) now gives
\(\mathbf a,\mathbf u,\tau\) integral over \(\Z\).
The monic equation gives the required source solution.

Conversely, for ordinary integer data take \(w=DT\)
and choose \(I,v\) by Lemma~\ref{lem:pole76} for
\(\mathbf z=(\mathbf a,\mathbf u,T)\). Subtract \(T\)
from the supplied cyclotomic argument to obtain \(X\).
Then \(Lw+\Phi(X+T)/N\) is an ordinary integer and
supplies \(t\).
\end{proof}

For instance take \(f(a,T)=aT-1\) at \(a=11\) with
\(S=\{11\}\). The monic equation is \(w-1=0\), whose
root is integral. The tested coordinate is \(1/11\).
The pole lemma excludes it. Testing only the scaled
root would lose this distinction.

\subsection{Real quadratic fields and quartic CM fields}

\begin{corollary}\label{cor:cm76}
Let \(F=\Q(\sqrt b)\) be a real quadratic field,
with \(b>1\) squarefree. Fix a finite set \(S\) of rational
primes. The following conclusions hold simultaneously for
\(K=F\) and for every quartic CM field \(K\) with maximal
real subfield \(F\), over every unital subring
\(R\subseteq A_S(K)\).
\begin{enumerate}
\item For each \(m\ge1\) one effective integer polynomial
with five witnesses defines \(\Z^m\) on \(R^m\).
\item Using the five-integer representation of
\cite[Theorem 1.1]{SX}, each computably enumerable subset
of \(\mathbb N\) is represented at ordinary nonnegative
inputs by one integer polynomial with nine witnesses over
\(R\). Using only the ten-integer theorem with one
nonzero coordinate in \cite[Theorem 1.1(ii)]{Sun21}
in its place gives fourteen witnesses.
\end{enumerate}
All positive instances in both assertions admit ordinary
integer witnesses. The polynomials depend on \(F,S\)
but require no splitting conditions on \(S\).
\end{corollary}
\begin{proof}
Enlarge \(S\) to be nonempty if necessary. Take
\(E=A^2-1=bc^2\) with \(4\mid c\), as in
Corollary~20.4 of~\cite{Full56}. We first work before localisation.
Use \cite[(32)]{Full56} for the free tuple \(\mathbf z\),
with a prime \(q\notin S\) and with
\[
 M=2^{16}\prod_{i=1}^m\prod_{j=0}^{4}
                          (1+2q(z_i+j))^8 .
\]
It cannot vanish on \(A_S(K)^m\), by reduction at \(q\).
For integral \(\mathbf z\), put \(H_0=\max_{i,\iota}
|\iota(z_i)|\) over all embeddings. If \(H_0\ge10\), take
a coordinate attaining it. Of the five shifts at most one
per embedding gives a factor of modulus less than one.
Some shift has modulus at least one for its factor at
every embedding, and at least \(H_0\) at a largest
embedding by the reverse triangle inequality. Every other
factor has nonzero integral norm. Consequently
\[
   |\operatorname{Norm}_{K/\Q} M|^{1/[K:\Q]}
                     \ge 256\max(1,H_0)^2 ,
\]
where the constant \(2^{16}\) suffices if \(H_0<10\).

As in the proof of Theorem~19.5 of~\cite{Full56},
an integral solution forces \(Y\ne0\), \(M\mid Y^2\),
and the two Pell squares of Lemma~19.3 of~\cite{Full56}.
Rigidity gives \(Y^2\in\Z\) by the proof of
Corollary~20.4 of~\cite{Full56}, which applies also to \(F\) itself.
The norm inequality gives the digit bound, so the same
subtraction over the normal closure gives
\(\mathbf z\in\Z^m\). Conversely ordinary integer digits
admit three ordinary integer witnesses by
Lemma~19.4 of~\cite{Full56}, choosing the first Pell ordinate
divisible by \(4M\) as in the proof of
Theorem~19.5 of~\cite{Full56}.

In \cite[(32)]{Full56} replace \(X\) by \(x+Y\) and take
\(Y\) as the last variable. The leading term is
\[
                       256 E^2 M^4 Y^{8m+12}.
\]
Indeed the digit expression has leading term \(-4Y^{2m+1}\),
and the square of the difference of the two radicands
times \((MY)^4\) supplies this term alone. Its coefficient
does not vanish even at localised arguments. Apply
Theorem~\ref{th:fields76} with \(d=4\) and free arguments
\(\mathbf z\). This proves the first assertion.

For the second, take the seven- or twelve-variable
equation of Corollaries~20.3 of~\cite{Full56} and~20.4 of~\cite{Full56},
using the same construction also over \(F\).
The proof there uses only \(F\) and the bound four
on the number of embeddings. Thus the same equation
works throughout this family. It has ordinary integer
solutions on positive inputs and no algebraic integer
solutions in the indicated fields on negative instances.
To apply the transfer with nonvanishing leading coefficient,
start these corollaries with the set of codes
\((e+j)^2+e\) for members \(e\) of the desired set and
\(j\ge0\). If the polynomial is identically zero, it represents every input
and we can use \(x_1=0\) instead. If needed multiply the equation by
\(1+2x_1^2\) to give it positive degree in the witnesses.
This factor never vanishes at algebraic integers.
A primitive integral direction off the highest form over
the rational function field of the code gives a unimodular
change with leading coefficient a nonzero polynomial in
the code alone. Now fix \(j\) with \(j^2\) greater than
every nonnegative real zero of this coefficient.
As in Corollary~20.3 of~\cite{Full56}, the code is injective
on the pairs. Applying Theorem~\ref{th:fields76} adds
two witnesses and proves the claim.
\end{proof}

For example the first assertion applies with the same
polynomial to all unital subrings of
\(\mathcal O_{\Q(\zeta_5)}[1/11]\) and of
\(\mathcal O_{\Q(\sqrt5)}[1/11]\). Here one can take
\(A=9\), since \(9^2-1=5\cdot4^2\). The prime eleven
has two places in the real subfield, so it cannot supply
the unique place required in Theorem~419.1 of~\cite{Full56}(ii).
The present result does not lower the four-witness bound
where that theorem applies.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}